\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.16in,top=1.04in,bottom=1.07in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Sayed Barez},pdftitle={The algebraic fixed-point problem for finite groups}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\HH}{\operatorname{Hom}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\aaa}{\mathbb A^1}
\newcommand{\vv}{\mathbf 1}
\newcommand{\GW}{\operatorname{GW}}
\title{\vspace{-1.1cm}\bfseries The algebraic fixed-point problem for finite groups}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
A finite group admits an algebraic action without a common fixed point on a smooth integrally acyclic complex affine variety if and only if it is not a Dress group. We realize every family of subgroups closed under conjugation and passage to subgroups and containing all Dress subgroups as the exact set of point stabilizers of a faithful action. The varieties are smooth rational affine complete intersections over $\mathbb Q$. Their real and complex loci are contractible, and they are unstably $\mathbb A^1$-contractible over every field of characteristic zero. The construction realizes a homomorphism of integral permutation lattices by a morphism of affine varieties and uses an incidence variety to remove the remaining reduced cohomology.
\end{abstract}

\section*{Introduction}

Let $G$ be a finite group. When must every algebraic action of $G$ on a smooth complex affine variety $X$ with the integral cohomology of a point have a common fixed point? This is the finite-group case of the acyclic fixed-point question discussed by Fankhauser \cite[pp.~1249--1251]{F}. It asks about the intersection $X^G$ of all the fixed loci. The individual elements may each have fixed points even when this intersection is empty.

Call $G$ a \emph{Dress group} if it admits a series
\[
 P\triangleleft H\triangleleft G,\qquad
 P\text{ a }p\text{-group},\quad H/P\text{ cyclic},\quad
 G/H\text{ a }q\text{-group}
\]
for some primes $p,q$, allowing trivial factors. Replacing $P$ by the largest normal $p$-subgroup of $H$ makes it normal in $G$ as well. Intersecting the series with a subgroup shows that this class is closed under passage to subgroups.

\begin{theorem}[Fixed points]\label{thm:A}
The following conditions on a finite group $G$ are equivalent.
\begin{enumerate}
\item $G$ is not a Dress group.
\item There is a smooth integrally acyclic complex affine $G$-variety $X$ with $X^G=\varnothing$.
\item There is a smooth rational affine complete intersection $X$ over $\C$ with a faithful algebraic $G$-action, contractible in the usual topology and in the unstable $\aaa$-homotopy category, such that $X^G=\varnothing$ and $X^H\ne\varnothing$ for every proper subgroup $H<G$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Stabilizers]\label{thm:B}
Let $\mathcal F$ be a family of subgroups of a finite group $G$, closed under conjugation and taking subgroups. There is a smooth rational affine complete intersection over $\C$, contractible in both senses of Theorem~\ref{thm:A}, with a faithful algebraic $G$-action whose point stabilizers are exactly $\mathcal F$ if and only if $\mathcal F$ contains every Dress subgroup of $G$.
\end{theorem}

For example, $A_5$ is nonabelian simple and so has no Dress series. It admits an action for which the stabilizers are precisely all its proper subgroups. For an abelian group the obstruction to a Dress series is the presence of at least three noncyclic Sylow subgroups. Indeed, the two end factors can absorb the full Sylow groups at two primes, and the product at the remaining primes must be cyclic. Thus $(\Z/30\Z)^2$ gives an abelian example.

\begin{theorem}[Rational models]\label{thm:C}
The varieties and actions in Theorems~\ref{thm:A} and~\ref{thm:B} can be defined over $\Q$ with both real and complex loci contractible. They are unstably $\aaa$-contractible after extension to every field of characteristic zero. All prescribed stabilizers occur at rational points, and no excluded stabilizer occurs at a geometric point.
\end{theorem}

All contractibility statements concern the underlying space after forgetting the action. The construction does not identify $X$ with affine space. It leaves open the fixed-point problem for $\A^n$ itself and the case of connected semisimple groups.

\paragraph{From topology to algebraic actions.}
For finite contractible complexes the group criterion is due to Oliver \cite{O}. The difficult direction here is to realize the absence of a global fixed point by a regular action on a smooth affine variety. We use the integral splitting of the augmented cellular chains \cite{KW} to produce two permutation lattices that are isomorphic although only one of their underlying sets has a global fixed point.

Sections~1 and~2 give smooth affine models of the lattices modulo constants. The main construction in Sections~3 and~4 realizes any equivariant map between the relevant lattices by pullback. Interpolation along parabolas separates even opposite directions, and the orders of vanishing record the matrix entries. Section~5 uses the resulting cohomology equivalence to construct a contractible affine variety while excluding the common fixed locus. This proves the topological assertion independently of motivic homotopy theory. Section~6 establishes unstable contractibility, Section~7 prescribes the point stabilizers, and Section~8 arranges the real and complex degrees simultaneously over $\Q$.

\section{From a complex to two permutation lattices}
For a Dress group, the Petrie--Randall fixed point congruence \cite[p.~1250]{F} on a mod-$p$ acyclic variety gives $\chi(X^G)\equiv1\bmod q$. Integral acyclicity suffices by universal coefficients, so this proves necessity in Theorem~\ref{thm:A}. Equivalently one can use Smith theory on $P$, the finite-order Lefschetz formula on $X^P$ for a generator of $H/P$, and then the Euler characteristic congruence for the $q$-group. Applied to each Dress subgroup this also proves necessity in Theorem~\ref{thm:B}, since the family is downward closed.

Fix a group $G$ outside this class. For a finite $G$-set $S$ write $\Z[S]$ for the lattice on its points and $\vv_S$ for their sum. 
\begin{lemma}\label{lem:sets}
There exist finite $G$-sets $A_0,B_0$ with
\begin{equation}
         A_0^G=\varnothing,\qquad B_0^G=\{*\},\qquad
                         \Z[A_0]\simeq\Z[B_0].
\end{equation}
\end{lemma}
\begin{proof}
By Oliver's theorem \cite{O,KW} there is a finite contractible $G$-complex without a fixed point. Use cellular chains of a $G$-CW complex, with each cell fixed pointwise by its stabilizer. Its augmented integral chains split equivariantly by \cite[Theorem~1.4 and Section~7]{KW}. We recall the argument to emphasize the integral assertion.

For a prime $p$ take a Sylow subgroup $P$. Every $J\le P$ has a mod-$p$ acyclic fixed subcomplex by Smith theory. Its augmented chains are thus exact over $\Z_{(p)}$ by finite generation and universal coefficients. Construct a $P$-equivariant chain contraction $s$ over this ring, taking each cell into chains on the fixed subcomplex of its stabilizer. Start with a $P$-fixed vertex for the augmentation. Inductively on an orbit representative $\sigma$ fill the cycle $\sigma-s\partial\sigma$ in the fixed subcomplex of its $P$-stabilizer. Each cell in the boundary has at least that stabilizer, so the cycle lies there. Extend by translation. The operator
\[
       [G:P]^{-1}\sum_{\tau\in G/P}\tau s\tau^{-1}
\]
is well defined on coset representatives and is a $G$-equivariant contraction over $\Z_{(p)}$ since the index is prime to $p$. Integral solvability follows because the equations for an equivariant contraction form a finite linear system over $\Z$ and its cokernel detects a nonzero obstruction at some prime if one exists. Splitting each term into boundaries and preceding boundaries identifies the direct sums in the two parities. Orient cells consistently on each orbit. The even cells give $A_0$, the odd ones plus the augmentation in degree $-1$ give $B_0$. This proves (1).
\end{proof}

We may enlarge both sets by the same $G$-set $F$ with $F^G=\varnothing$. Require $F$ to contain $G/J$ for every proper subgroup $J$ and at least three free orbits. In particular $\Z[F]$ splits as $\Z\vv_F\oplus T$ because the sizes of the coset sets for the Sylow subgroups have gcd one, giving an invariant integral functional with value one on $\vv_F$. Each Sylow subgroup is proper. Let $A=A_0\sqcup F$, $B=B_0\sqcup F$, $I=B\setminus\{*\}$. Then
\begin{equation}
             \Z[I]\simeq\Z[B]/\Z\vv_B\simeq\Z[A]/\Z\vv_A .
\end{equation}
The first identification uses the omitted fixed point. For the second, removing the full constant vector on either side removes precisely the split copy of $\Z$ in $\Z[F]$, by projection along that vector. More explicitly, write $v+t+n\vv_F$ in $\Z[A_0]\oplus T\oplus\Z\vv_F$. The map to $(v-n\vv_{A_0},t)$ has kernel $\Z\vv_A$. The same formula on the other side reduces the assertion to (1).

\section{Smooth models for the lattices}
We first choose the enlargement $F$ concretely so that $B$ is the set of simple zeros of an equivariant polynomial $h_B:W\to W$ with $W^G=0$ and $\dim W\ge3$.

\paragraph{A root set with one fixed point.}
For each orbit $O$ in $B_0-\{*\}$ and in the required list of extra orbits use a separate copy of the sum-zero representation $W_O\subset\C[O]$. For $d=|O|\ge3$ take
\[
       (h_O(z))_i=z_i^2-z_i-\frac1d\sum_{j\in O}(z_j^2-z_j).
\]
The roots are the origin and two-value tuples. The two values add to one and the zero-sum condition determines them from their multiplicities, which cannot be equal. The roots are simple. At a nonzero root, each vector in the kernel of the differential becomes constant after multiplying its entries by the respective $2z_i-1$. These two nonzero factors are opposite, and the multiplicities are unequal. Thus the vector was zero. At zero the differential is minus the identity. Choosing the exceptional value in a single slot gives a copy of $O$ among the roots. For $d=2$ use $z^3-z$ on the sign line, with two nonzero roots exchanged.

Take the direct sum $W$ of these representations and the product map. Its only fixed root is the origin. Roots supported on one summand supply all specified orbits, disjointly. All surplus points are absorbed into $F$ and the same $F$ is added to $A_0$. This realizes exactly the situation of (2).

\paragraph{A root set with no fixed point.}
On $V=\C[A]\oplus\C$ use coordinates $v=((v_a)_{a\in A},\lambda)$ and the equivariant map
\[
  h_A(v)=\left((v_a^2-v_a)_{a\in A},
     \ \sum_a v_a-1+\lambda\sum_a v_a\prod_{a'\ne a}(1-v_{a'})\right).
\]
Its roots are the individual basis vectors with $\lambda=0$, and all are simple. Indeed if the number of entries equal to one differs from one, the last equation cannot hold. With one such entry the coefficient of $\lambda$ is one.

\paragraph{A common construction.} Given either $h:U\to U$, an $r$-dimensional representation $R$ with $r\ge3$ and $N\ge1$, put
\[
 S(h,R,N)=
 \{(v,x,K)\in U\times R\times\HH(\Sym^N R,U)\mid
                       h(v)=K x^{\otimes N}\}.
\]
Write $E_a$ for $x=0,v=a$ at a root of $h$. The variety is a smooth affine complete intersection. At $x\ne0$ vary $K$ and at $x=0$ vary $v$ for surjectivity of the differential. Above $x\ne0$ one has a Zariski locally trivial affine bundle over $U\times(R-\{0\})$. The $E_a$ are disjoint affine spaces of codimension $r$, with normal coordinates $x$. The open part is dense and irreducible.

\begin{lemma}\label{lem:cohom}
The only possibly nonzero positive-degree integral cohomology is
\begin{equation}
            H^{2r}(S,\Z)=
            \bigoplus_{h(a)=0}\Z[E_a]\bigg/\Z\sum_a[E_a].
\end{equation}
\end{lemma}
\begin{proof}
The boundary from degree $2r-1$ of the complement to the Thom groups of the closed pieces is the diagonal map $\Z\to\bigoplus_a\Z$, by naturality under projection to $R$, which is transverse to zero. All orientations are complex. The long exact sequence of the pair gives (3).
\end{proof}

\section{Realizing every equivariant integral matrix}
We next construct an equivariant polynomial morphism
\[
         f:S_A=S(h_A,R,N)\ \longrightarrow\ D=S(h_B,R,1)
\]
realizing (2) by pullback under (3). In fact the following method realizes \emph{any} $G$-linear map from $\Z[I]$ to $\Z[A]/\Z\vv_A$, with $N$ sufficiently large. It is important that $R^G=0$. The construction needs no nontrivial character of $G$. In $\Z[B]/\Z\vv_B$ we always use the basis indexed by $I=B-\{*\}$.

For each $b\in I$ write the desired image of the basis element as $-\sum_a k_{ab}[E_a]$, with $k_{ab}$ strictly positive integers. A common constant can be added in each column. Use an invariant array, $k_{ga,gb}=k_{ab}$. Indeed a representative of a column is already invariant under the stabilizer of that column, since its difference with a translate is constant and has sum zero. Choose $N>\max k_{ab}$ and set
\[
                           P_b(v,t)=\sum_{a\in A}v_a\,t^{k_{ab}} .
\]

\paragraph{Parabolas and first derivatives.} In the complex permutation module on $I$ let $U_0$ be the direct sum of the sum-zero subspaces of its orbits. Take $R=U_0\oplus U_0$. The free orbits included above ensure $r\ge3$ and the definition gives $R^G=0$. Subtract the orbit average from each standard basis vector to get a vector $e_b$ in $U_0$. These are nonzero and pairwise distinct. Set
\[
    d_b=(e_b,0),\qquad \gamma_b(t)=(t e_b,t^2e_b).
\]
Choose linear functions $\ell_b$ on the first summand dual to $e_b$ in the sense $\ell_b(e_b)=1$ and translate them equivariantly, using averaging over the stabilizer. Extend them by zero on the second summand. Then
\[
           t_b=\ell_b(x),\qquad \xi_b=x-\gamma_b(t_b)\in\ker\ell_b
\]
are polynomial coordinates on $R$, with inverse $(t,\xi)\mapsto\gamma_b(t)+\xi$. Distinct parabolas meet only at zero. Equality of their two nonzero first components and their two second components forces equality of the parameters, then of the vectors. This remains true for an orbit of size two, where a construction with lines would identify the two directions.

Let $J_b$ be the ideal of the parabola in $\C[R]$, generated by the components of $\xi_b$. For a single sufficiently large $M\ge1$ there is an equivariant polynomial $w:V\times R\to R$ satisfying
\begin{equation}
 w(v,x)\equiv t_b^M\big(d_bP_b(v,t_b)+\xi_b\big)
                         \pmod {J_b^2}\qquad(b\in I).
\end{equation}
For each $b$ the zero set of $J_b^2+\bigcap_{c\ne b}J_c^2$ is contained in the origin, so a power of $t_b$ belongs to this sum by the Nullstellensatz. Take a common exponent and choose $u_b\in\bigcap_{c\ne b}J_c^2$ congruent to $t_b^M$ modulo $J_b^2$. Multiply each parenthesis in (4) by $u_b$ and sum. Averaging the resulting polynomial over $G$ preserves the prescriptions since the entire list is equivariant. In particular $w(v,0)=0$.

\paragraph{Isolating the prescribed pieces.} Regard $w$ as a map on $S_A$. In its zero scheme distinguish
\[
                Z_b=\{t_b\ne0,\ \xi_b=0,\ P_b(v,t_b)=0\}.
\]
These pieces are closed in $S_A$. Any limit at $t_b=0$ on the parabola must have $x=0$, hence $v=a$ a root. On the inverse image of the parabola, locally there,
\[
        v-a\in(t_b^N),\qquad P_b(v,t_b)=t_b^{k_{ab}}\cdot\text{unit}.
\]
In fact $h_A(v)=K\gamma_b(t_b)^{\otimes N}$ and the components of $h_A$ generate the maximal ideal of $a$ locally in $V$. The strict choice of $N$ gives the unit assertion. Thus the open zero locus cannot accumulate there. The argument applies at every finite value of $K$.

Each $Z_b$ is also open in the zero scheme of $w$, including scheme structure. In the decomposition $R=\ker\ell_b\oplus\C d_b$, the first block of $w$ is $(t_b^M I+O(\xi_b))\xi_b$ and the second is $t_b^M P_b+O(\xi_b^2)$. On an open neighborhood of $Z_b$ the first matrix is invertible and $t_b$ is a unit, so the equations are related to $(\xi_b,P_b)$ by an invertible matrix. This also shows that no restriction on the residual zeros of $w$ is needed. Since different parabolas are disjoint off the origin, the $Z_b$ are pairwise disjoint. Their complement in the zero scheme is open and closed, even if it has nilpotents.

Prescribe $z=b$ on the piece $Z_b$ and $z=*$ on that remaining part, with these roots regarded as points of $W$. This gives an equivariant map of the zero scheme to $W$. Lift it to a polynomial map on $S_A$ and average over $G$. The components of $h_B(z)$ then belong to the ideal of the components of $w$. Writing $h_B(z)=Yw$ and averaging the coefficient matrix gives an equivariant $Y$. Thus
\[
                          f=(z,w,Y):S_A\to D
\]
is a regular equivariant map.

\section{The integral calculation}
Denote by $T_b$ the piece $w=0,z=b$ of $D$.
\begin{proposition}\label{prop:realize}
For every $b\in I$ the morphism of Section~3 satisfies
\[
      f^*[T_b]=-\sum_{a\in A}k_{ab}[E_a]\quad\text{in } H^{2r}(S_A,\Z).
\]
Thus the choice (2) gives an integral cohomology equivalence.
\end{proposition}
\begin{proof} Use the complex Thom class of zero in $\C^r$. Pullback by a map to $\C^r$ gives a class with support on the zero set and zero ordinary image in positive degree. On disjoint closed pieces it splits by excision. An invertible change of the tuple by a matrix of regular functions on a neighborhood preserves this supported class, since it is a pullback of the oriented Thom class of the trivial vector bundle. These statements also hold for nonsmooth zero sets. More precisely, for a tuple $u$ on $S_A$ the supported class is the pullback of the canonical class of $(\C^r,\C^r-\{0\})$ into $H^{2r}(S_A,S_A-u^{-1}(0);\Z)$. For an invertible matrix depending on the point of $S_A$, use the bundle automorphism over the identity on $S_A$ to compare the two classes.

On $S_A$ use the auxiliary tuple $(\xi_b,P_b(v,t_b))$. Its zero set consists of $Z_b$ together with all $E_a$, disjointly. Its coefficient on the Thom class of $E_a$ is $k_{ab}$. Indeed in a transverse complex disk at a point of $E_a$ hold $K$ constant. Then $x$ gives local coordinates, since the root $a$ is simple. After setting $\xi_b=0$, the remaining equation is $t_b^{k_{ab}}$ times a unit. Its local degree is the positive integer $k_{ab}$.

The ordinary image of the contribution on $Z_b$ is therefore
\[
                             -\sum_a k_{ab}[E_a].
\]
On that piece (4) computes the same supported class using $w$. Since $w$ gives normal coordinates for $T_b$, the piece in question is exactly the pullback contribution for $[T_b]$ and there are no others. This proves the claimed realization. Choosing (2) now makes $f$ an integral cohomology equivalence by (3).
\end{proof}

\section{A smooth affine incidence variety}
The preceding morphism has a source with no global fixed point and a target containing a fixed point. We use the graph of this morphism as the exceptional locus of a projection to affine space.

Write $D=\{h=0\}$ in its ambient representation $P$, with $h:P\to W$ the map $(z,w,Y)\mapsto h_B(z)-Yw$. Let $U$ be the ambient representation of $S_A$. The graph of $f$ in $P\times U$ has equations $q=0$ valued in a representation $Q$. Use the defining equations of $S_A$ and the difference between the $P$-coordinates and an equivariant polynomial lift of $f$ to $U$. Elimination shows these equations generate the graph ideal, and $dq$ is surjective on the graph. The map $h$ pulled from $P$ vanishes on it. Thus
\[
                                 h=\Lambda _0 q
\]
with $\Lambda _0$ a polynomial matrix, chosen equivariant by averaging.

We need a pointwise surjection even away from the graph. Put
\[
 J=\HH(Q\otimes Q,W),\quad P'=P\times U\times J,\quad Q'=Q\oplus J.
\]
Writing $\gamma$ for the extra coordinate of $P'$ put $g=(q,\gamma)$ and define a matrix $\Lambda :Q'\to W$ depending on the base point by
\[
                 \Lambda (a,\delta)=\Lambda _0a+\gamma(q,a)-\delta(q,q).
\]
We have $\Lambda g=h$. Where $q\ne0$ the last term gives surjectivity. Where $q=0$ we have $dh=\Lambda _0\,dq$, which forces $\Lambda _0$ surjective by smoothness and the full differential rank of the equations of $D$.

Take the affine variety with projection $\pi$ to $P'$ defined by
\begin{equation}
 Z=\{(p,L)\in P'\times\HH(W,Q'):\ \Lambda (p)L=1_W,\quad Lh(p)=g(p)\}.
\end{equation}
Every equation is equivariant. At any common fixed point $h(p)=0$ since $W^G=0$, whence $g(p)=0$. Its projection on $S_A$ would be fixed, impossible since $R^G=0$ for the representation used as the $x$-space in Section~3 and $A^G=\varnothing$.

Set $D'=D\times U\times J$ and let $E'\subset D'$ be $g=0$, the graph at $\gamma=0$. The choices $\Lambda L=1$ form an affine bundle modeled on $\HH(W,\ker \Lambda )$. There the second equation takes values in $\ker \Lambda $. Over $P'-D'$ it cuts out an affine bundle, since evaluation on the nonzero $h(p)$ is surjective. Over $D'$ it gives precisely the bundle of splittings over $E'$, denoted by $Z_0$.

Along $Z_0$ the differential of $g-Lh$ in the splitting bundle is $(1-L\Lambda )dg$, surjective onto $\ker \Lambda $ because $dg$ is surjective along $E'$. Thus $Z$ is smooth. Moreover $h\circ\pi$ is transverse to zero. Given $a\in W$, choose a base tangent vector with $dg=La$ and lift it to the splitting bundle. It satisfies the linearized second equation and $dh=\Lambda \,dg=a$. Hence $Z_0$ has codimension $c=\dim W\ge3$ with normal bundle pulled back from $D'\subset P'$. No component lies in $Z_0$, since the differential of $h\circ\pi$ has full rank there. The open affine bundle is thus dense, proving irreducibility and rationality.

For the complete intersection assertion one may forget the group action. The kernel of the surjective matrix $\Lambda $ on affine space is a trivial bundle by Quillen--Suslin \cite{Qu,Su}. Choose a polynomial splitting and a basis for the kernel. In these coordinates the splitting bundle is an affine space and the equation $g-Lh=0$ has exactly $\dim Q'-c$ scalar entries in that basis. They have full differential rank everywhere on their zero set, as proved above.

Every proper subgroup $H<G$ fixes a root of $A$, by the inclusion of $G/H$ in $F$. Taking $x=0$ and $K=0$ gives an $H$-fixed point of $S_A$ and therefore of $E'$. At this point $\Lambda $ is an $H$-equivariant surjection and a linear splitting can be averaged over $H$. Thus $Z^H$ is nonempty.

\paragraph{Topological contractibility.} The maps on complements and closed parts in
\[
 \begin{array}{ccc}
     Z_0&\longrightarrow& Z\\
     \downarrow&&\downarrow\pi\\
     D'&\longrightarrow&P'
 \end{array}
\]
are integral cohomology equivalences. On the complements this follows from the affine bundle. On the closed parts the projection $Z_0\to E'\simeq S_A$ is an affine bundle, and its composite with $f$ equals the projection to $D$ through $D'$. Thus Proposition~\ref{prop:realize} applies.

Transversality gives a map of integral Thom sequences with these comparison maps, so $Z$ has the cohomology of affine space. Removing a closed smooth complex submanifold of codimension at least two does not change the fundamental group, by transversality for loops and disks. Apply this on both sides, and use the affine bundle on the complements. Thus $Z$ is simply connected. Smooth complex affine varieties have finite CW type, so integral acyclicity and simple connectivity give contractibility. In particular the proof for ordinary topology is complete without the next section.

\section{Unstable \texorpdfstring{$\aaa$}{A1}-contractibility}
Work over $\C$ in the pointed motivic homotopy category, using the Nisnevich topology. Write $\mathcal S_r=(\mathbb P^1)^{\wedge r}$ with base point at infinity in each factor. We use homotopy purity \cite[Section~3, Theorem~2.23]{MV} and the fact that a Zariski locally trivial affine-space bundle is an $\aaa$-weak equivalence by descent. We first show
\begin{equation}
                  S(h,R,N)\ \simeq_{\aaa}\
                       \bigvee_{\#h^{-1}(0)-1}\mathcal S_r .
\end{equation}

\paragraph{An affine bundle over the one-root open set.}
Choose one root $a$. In $S=S(h,R,N)$ delete the other closed pieces $E_b$ and call the open $S_a$. Here is an affine-space bundle over $S_a$ whose total space is itself affine space. Set $B=\Sym^N R$, $X=x^{\otimes N}$, and choose a polynomial matrix $M_a(v)$ with
\[
             h(v)=M_a(v)(v-a),\qquad M_a(a)=dh_a
\]
by polynomial differences. On the affine space of $x$, $L\in\HH(B,U)$, and $J\in\HH(\bigwedge^2 B,U)$ put
\[
            v=a+LX,\qquad K=M_a(v)L+J(X\wedge -).
\]
The image is in $S_a$ since $KX=h(v)$, and $x=0$ gives $v=a$.

Over a point of $S_a$ these are linear equations in $L,J$. When $X\ne0$, choose $LX=v-a$, then express the discrepancy $K-M_a(v)L$, which kills $X$, by contraction with $X$ of an alternating form. When $X=0$, $M_a(a)$ is invertible and $L$ is determined, while $J$ is free. The rank of the system in $(L,J)$ is $(\dim B)(\dim U)$ in both cases. In the first case there are $\dim U$ conditions on $LX$ and $(\dim B-1)\dim U$ independent conditions on the remaining output. Constant rank gives a locally split affine bundle. Thus $S_a$ is $\aaa$-contractible.

Point $S$ in $S_a$. Collapsing $S_a$ now gives an equivalence with its homotopy cofiber. Purity computes the latter as the wedge of the Thom spaces of the other $E_b$ with normal coordinates $x$. This proves (6). For applying (6) to $f$, choose the basepoint of $S_A$ on a retained $E_a$ and the image basepoint in $T_*$. In fact $x=0$ always has label $*$.

\paragraph{Why the integral calculation suffices here.} Morel's motivic degree theorem \cite[Corollary~3.7]{M} gives
\[
                [\mathcal S_r,\mathcal S_r]_{\aaa,*}
                             \simeq \GW(\C)=\Z,\qquad r\ge2 .
\]
Under complex realization the degree is the ordinary degree. Equivalently the realized homomorphism between these infinite cyclic groups sends the identity to degree one. For a map of the finite wedges in (6), take each inclusion on the source and each projection on the target. These entries act on reduced $\aaa$-homology by the integer degree times the identity, by additivity on suspensions. Reduced $\aaa$-homology takes finite wedges to direct sums, so the entries determine its map in every degree. No assertion that maps of wedges are determined by their entries in arbitrary degrees is needed.

By Section~4 this integer matrix for $f$ is unimodular, since its transpose in dual bases gives the integral cohomology isomorphism. In particular $f$ acts isomorphically on all reduced $\aaa$-homology sheaves. The same holds after smashing with any $\mathcal S_c$, directly by taking the suspended entries and using the degree theorem at $r+c$.

\paragraph{The transverse square.}
Apply purity again to the transverse square of Section~5. The map on cofibers is
\[
        \mathcal S_c\wedge (Z_0)_+\longrightarrow
        \mathcal S_c\wedge (D')_+ ,
\]
where $+$ adds a disjoint basepoint. Indeed the trivializations match under $dh$ and $d(h\circ\pi)$, and the deformation to the normal bundle is functorial for this transverse square \cite[Theorem~2.10 and its proof]{WW}. In local equations one pulls back the generators $h_i/t$ of the deformation algebra to $(h_i\circ\pi)/t$, with $t$ the deformation parameter. On the special fiber these maps identify the given normal coordinates. On the closed parts we have $f$ up to affine bundles and projections. Thus the cofiber map is an $\aaa$-homology isomorphism by the preceding paragraph, splitting off the common sphere summand using compatible rational points. Explicitly, for a pointed variety $(Y,y)$ the inclusion $S^0\to Y_+$ sending the nonbasepoint to $y$ has a retraction collapsing $Y$ to the nonbasepoint. Its cofiber is $(Y,y)$. After smashing with $\mathcal S_c$ this gives a split sequence in reduced homology, natural for pointed maps. The map on complements is an $\aaa$-equivalence. The long exact sequences for reduced $\aaa$-homology give
\[
                         \widetilde H_i^{\aaa}(Z)=0
                         \qquad\text{for every }i .
\]

\paragraph{Connectivity.} We include the argument for passing from these homology sheaves to unstable contractibility. The open $P'-D'$ is $\aaa$-chain connected over every extension field. Two points can be joined through a general intermediate point by two affine lines avoiding the closed set of codimension $c\ge3$. Indeed the union of lines from a fixed outside point meeting $D'$ has closure of dimension at most $\dim D'+1$. This also gives chain connectivity of $Z-Z_0$, since the affine bundle on each line is a torsor under a vector bundle, with a section by affineness, and the fibers are affine spaces.

Each point of $Z_0$ can also be joined to the open part by a polynomial curve over its field of definition. Use the global polynomial splitting and basis from Section~5. With $L_0$ the splitting write $g=L_0 h+j k$ where $j$ embeds the trivial kernel bundle and $k$ is a vector of polynomials. The defining equation on the affine space of matrices $M$ is
\[
                                   M h=k .
\]
At a point $(p_0,M_0)$ over $Z_0$, $h=k=0$ and $d(h,k)$ is onto because $dg$ is onto there. Choose a base tangent $v$ with $dh(v)\ne0$ and $dk(v)=M_0dh(v)$. Take $p(t)=p_0+tv+t^2w$ for a general constant vector $w$. For $t\ne0$ this avoids $D'$ since the incidence of bad $(t,w)$ has dimension $\dim P'+1-c<\dim P'$. All fields here are infinite.

The components of $h(p(t))/t$ generate the unit ideal in the polynomial ring on the line, since they have no common geometric zero, including at zero. The vector $k(p(t))-M_0 h(p(t))$ is divisible by $t^2$. Thus there is a polynomial matrix $N(t)$ with
\[
              N(t)\frac{h(p(t))}{t}
                        =\frac{k(p(t))-M_0 h(p(t))}{t^2}.
\]
The curve with matrix $M_0+tN(t)$ does the job. This proves $\aaa$-chain connectivity of $Z$ and hence $\aaa$-connectivity \cite[Proposition 2.11]{AD}.

For any strongly $\aaa$-invariant sheaf of groups $\mathcal G$ the restriction in $H^1_{\rm Nis}(-,\mathcal G)$ across a complement of codimension at least three is bijective \cite[Corollary 4.12]{AD}. Applying it to $Z$ and to $P'$, and using the affine bundle on the open parts, shows that every such torsor on $Z$ is trivial. Here $B\mathcal G$ is $\aaa$-local, so the affine bundle induces a bijection on these torsor classes. Indeed $P'$ is affine space and every Nisnevich torsor over a field is trivial. The assertion holds with a chosen trivialization at a basepoint as well, since a constant change of trivialization extends. The classification by the $\aaa$-fundamental group \cite[Theorem 3.30]{AD} gives $\pi_1^{\aaa}(Z)=1$ by taking $\mathcal G$ to be that strongly $\aaa$-invariant sheaf itself \cite[Theorem~3.10]{AD}. Its identity endomorphism then equals the trivial homomorphism.

The $\aaa$-Hurewicz theorem would identify a first nonzero higher homotopy sheaf with the homology sheaf in that degree \cite[Section~5.3]{WW}. Thus all vanish and $Z$ is unstably $\aaa$-contractible by the $\aaa$-Whitehead theorem \cite[Theorem 3.4]{AD}. Multiplying by the regular representation preserves every assertion and ensures faithfulness. This finishes Theorem~\ref{thm:A}.\hfill\qedsymbol

\section{Prescribing the stabilizers}
Let $\mathcal F$ be as in Theorem~\ref{thm:B} and contain all Dress subgroups. For each subgroup $J$ outside $\mathcal F$, use Theorem~\ref{thm:A} for $J$ to obtain a variety $Z_J$ with no $J$-fixed point and with points fixed by every proper subgroup of $J$. Form
\[
           Y_J=\{f:G\to Z_J\mid f(gj)=j^{-1}f(g)
                                         \text{ for }j\in J\}
\]
with the action of $G$ by left translation on the argument. This is a product of copies of $Z_J$ indexed by $G/J$, with algebraic action.

For any $H\le G$ we have
\[
                  Y_J^H\simeq
                \prod_{g\in H\backslash G/J} Z_J^{\,g^{-1}Hg\cap J}.
\]
Indeed the intersections displayed are the precise consistency conditions for choosing the images of double-coset representatives. If $H\in\mathcal F$ they are all proper in $J$, by closure under conjugation and taking subgroups. If $H\notin\mathcal F$, take $J=H$ and the identity double coset to see an empty factor.

Now take the product of all these $Y_J$ and the regular representation of $G$, using a point for an empty product. Its subgroups with a fixed point are precisely those in $\mathcal F$. In the regular representation the indicator vector of $H$ has stabilizer exactly $H$ for the left translation action. Pairing it with any $H$-fixed point of the other factors therefore realizes $H$ exactly. The finite product preserves rationality, smoothness, the affine complete intersection property and both contractibility statements. This proves Theorem~\ref{thm:B}.\hfill\qedsymbol

\begin{corollary}
If a complex reductive group $L$ has torus identity component $T$, it admits an algebraic action without a common fixed point on a smooth integrally acyclic affine variety exactly when $L/T$ is not a Dress group.
\end{corollary}
\begin{proof}
The fixed locus $X^T$ is integrally acyclic by torus Smith theory \cite[p.~1250]{F} and is smooth affine. Apply necessity to the component group acting there. For sufficiency pull back the action of Theorem~\ref{thm:A} and multiply by a faithful representation of $L$.
\end{proof}

\section{A construction over the rational numbers}
We prove Theorem~\ref{thm:C} by modifying the choice of exponents in Section~3. The modification makes the comparison invertible in both real and complex topology.

\paragraph{Necessity over other fields.}
The same group criterion is necessary for geometric absence of fixed points on a smooth $\aaa$-contractible variety over a characteristic-zero field. One can pass to a complex model if the field embeds in $\C$. More directly the mod-$p$ \'etale cohomology after passage to an algebraic closure is trivial in positive degrees by homotopy invariance and Nisnevich descent \cite{Milne}. Spread the variety and action to a finitely generated characteristic-zero subfield and embed it in $\C$. The geometric finite-coefficient cohomology is unchanged by extension of algebraically closed fields. For compact supports this follows by compactification and proper base change, and for ordinary cohomology by smooth Poincar\'e duality. Comparison with singular cohomology gives precisely the mod-$p$ acyclicity used in Section~1. Emptiness of a fixed subscheme is also unchanged by field extension.

\paragraph{Simultaneous degrees.} The root constructions have rational coefficients and all their roots are rational. The representations, parabolas and equivariant first-order prescriptions can likewise be chosen over $\Q$. Every averaging operation divides only by a group order. It remains to produce an isomorphism over the Grothendieck--Witt ring as well as over $\Z$.

Write the columns of (2) as $\sum_a m_{ab}[E_a]$ with an invariant integral array. Choose $c$ and $L\ge1$ with $0\le m_{ab}+c\le L$ for all entries. Use $L$ copies of the parabola configuration indexed by $j=1,\ldots,L$ in separate pairs of summands of $R$, with $G$ acting trivially on the index $j$. Take
\[
       k_{abj}=\begin{cases}
            1&j\le m_{ab}+c,\\
            2&j>m_{ab}+c.
       \end{cases}
\]

Use $P_{bj}=\sum_a v_a t^{k_{abj}}$ and take $N=3$. The different copies of a given parabola meet only at zero, by the direct sum decomposition. The prescription (4) still applies to this full list. Take $M$ even, increasing it if necessary. The ideal containment for the interpolation follows over $\Q$ by checking over an algebraic closure and faithful flatness. Assign all $L$ prescribed pieces for $b$ to that same label. The complex contribution of the $j$th copy in Section~4 is $-k_{abj}$. The sum is $m_{ab}+c-2L$, giving the required matrix modulo constants.

On real points the analogues of the relative Thom calculations hold in degree $r$, with the common orientation of the $x$-space used also for the $w$-space. In the comparison of equations use $d_{bj}P_{bj}+\xi_{bj}$ as the auxiliary map to this common space. At zero the change of coordinates and the identification in the output have the same linear part. Thus the real local degree is one for $k=1$ and zero for $k=2$. This follows by setting $\xi=0$ and using $t^k+O(t^3)$ with positive leading coefficient. On the prescribed piece $t\ne0$ the matrix relating the auxiliary and actual equations restricts to $t^M$ times the identity by (4), hence has positive determinant there. The real pullback coefficients are therefore $-m_{ab}-c$. Modulo constants they give the negative of the original isomorphism. The normal bundles in the real version of Section~5 have matching trivializations. The real Thom sequences give integral acyclicity by the same comparison. Since the real codimension is $\dim W\ge3$, transversality of loops and disks again gives simple connectivity. The real loci have finite CW type by semialgebraic triangulation. This proves contractibility on real as well as complex points.

\paragraph{The degree matrix over $\Q$.} The bundle and purity identifications of Section~6 hold over $\Q$. The degree entries now lie in $\GW(\Q)$. Their ranks and signatures give the complex and real topological degrees by Morel's comparison \cite[pp.~17--18]{M}. This can also be checked on the one-dimensional forms $\langle a\rangle$, represented by multiplying one coordinate by $a$. The two topological degree matrices are unimodular by the preceding computation.

An element $D$ of $\GW(\Q)$ with both rank and signature equal to $\pm1$, independently, is a unit. Subtract the corresponding one of $1,-1,\langle-1\rangle,-\langle-1\rangle$ to obtain rank and signature zero. By diagonalization the difference lies in the ideal generated by $\delta_a=\langle a\rangle-1$ for $a>0$ rational. Each positive rational is a sum of four rational squares by Lagrange's theorem after clearing a square denominator. Left multiplication by a quaternion of norm $a$ gives an isometry $4\langle a\rangle=4\langle1\rangle$. Thus $4\delta_a=0$, and $\delta_a^2=-2\delta_a$ implies $\delta_a^3=0$. A finite sum of commuting nilpotents is nilpotent. This proves the unit assertion.

Apply it to the determinant of the degree matrix. The matrix is invertible over $\GW(\Q)$, so it induces isomorphisms on the reduced $\aaa$-homology of the wedges. Indeed the endomorphisms of a summand act on its reduced homology by a ring homomorphism, since the sphere is a suspension. The inverse matrix acts on the direct sum. The same holds upon further suspension, since suspension preserves the identity and the addition and composition of sphere endomorphisms in these dimensions. All steps of Section~6 now apply over $\Q$. Extension of the base field preserves these equivalences by derived pullback, since base change preserves Nisnevich distinguished squares and affine-line projections. All required roots, linear splittings at the fixed roots and indicator vectors in Section~7 exist over $\Q$. This proves Theorem~\ref{thm:C}.\hfill\qedsymbol


\begin{thebibliography}{99}
\small
\bibitem{AD} A.~Asok and B.~Doran,
\href{https://arxiv.org/abs/0902.1564}{\emph{$\aaa$-homotopy groups, excision, and solvable quotients}},
Adv. Math. \textbf{221} (2009), 1144--1190.

\bibitem{F} M.~Fankhauser,
\href{https://doi.org/10.5802/aif.1495}{\emph{Fixed points for reductive group actions on acyclic varieties}},
Ann. Inst. Fourier \textbf{45} (1995), 1249--1281.

\bibitem{KW} P.~H.~Kropholler and C.~T.~C.~Wall,
\href{https://doi.org/10.5565/PUBLMAT_55111_01}{\emph{Group actions on algebraic cell complexes}},
Publ. Mat. \textbf{55} (2011), 3--18.

\bibitem{Milne} J.~S.~Milne,
\href{https://www.jmilne.org/math/CourseNotes/LEC.pdf}{\emph{Lectures on \'etale cohomology}},
Sections~17--21 and~24.

\bibitem{M} F.~Morel,
\href{https://www.claymath.org/wp-content/uploads/2024/12/Morel-lecture-ms.pdf}{\emph{$\aaa$-homotopy and $\aaa$-algebraic topology over a field, a survey}},
Corollary~3.7 and the discussion on pp.~17--18.

\bibitem{MV} F.~Morel and V.~Voevodsky,
\href{https://doi.org/10.1007/BF02698831}{\emph{$\aaa$-homotopy theory of schemes}},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{90} (1999), 45--143.

\bibitem{O} R.~Oliver,
\href{https://doi.org/10.1007/BF02565743}{\emph{Fixed-point sets of group actions on finite acyclic complexes}},
Comment. Math. Helv. \textbf{50} (1975), 155--177.

\bibitem{Qu} D.~Quillen, \emph{Projective modules over polynomial rings},
Invent. Math. \textbf{36} (1976), 167--171.

\bibitem{Su} A.~A.~Suslin, \emph{Projective modules over a polynomial ring are free},
Soviet Math. Dokl. \textbf{17} (1976), 1160--1164.

\bibitem{WW} K.~Wickelgren and B.~Williams,
\href{https://sites.math.duke.edu/~kgw/papers/UnstableA1Handbook.pdf}{\emph{Unstable motivic homotopy theory}},
Sections~2 and~5.3.
\end{thebibliography}
\end{document}